\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,xcolor,fancyhdr}
\usepackage[bookmarksnumbered,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{153949}
\definecolor{accent}{HTML}{086358}
\hypersetup{linkcolor=accent,citecolor=accent,urlcolor=accent,
pdfauthor={coharuhi},
pdftitle={Weak pigeonhole principles for all first-order formulas},
pdfsubject={Cofinal extensions and conservation in weak arithmetic},
pdfkeywords={bounded induction, collection, weak pigeonhole principle, Lean}}
\newcommand{\ID}{I\Delta_0}
\newcommand{\BS}{B\Sigma_1}
\newcommand{\EA}{\ID+\mathrm{exp}}
\newcommand{\wbd}{\mathrm{WPHP}(\Delta_0)}
\newcommand{\wall}{\mathrm{WPHP}(\mathrm{FO})}
\newcommand{\dual}{\mathrm{dWPHP}(\mathrm{FO})}
\newcommand{\both}{\mathsf W}
\newcommand{\pp}{\mathbb P}
\newcommand{\st}{\operatorname{st}}
\newcommand{\cfb}{\preccurlyeq_{\Delta_0,\mathrm{cf}}}
\newcommand{\ind}{\mathbf 1}
\newcommand{\sh}[1]{\par\addvspace{.55\baselineskip}\noindent
  \textbf{\color{accent}#1.}\nobreak\enspace\ignorespaces}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Weak pigeonhole principles\\[3pt]
for all first-order formulas\par}
\vspace{9pt}
{\large coharuhi\par}
\vspace{3pt}
{\small\href{https://github.com/coharuhi/arithmetic/issues}{github.com/coharuhi/arithmetic/issues}
\quad$\cdot$\quad 4 January 2027}
\end{center}
\begin{abstract}
Every countable model of bounded induction and the weak pigeonhole
principle for bounded formulas has a countable cofinal
bounded-elementary extension satisfying $\BS$ in which no first-order
formula with parameters defines a partial surjection from $[b]$ onto
$[2b]$ for any positive $b$. This also rules out injections in the
opposite direction. The resulting theory is conservative for strict
prenex $\Pi_2$ sentences. We formalize the semantic result in pure
arithmetic in Lean.

With exponentiation we can instead preserve any countable family of
cuts. In particular, both weak pigeonhole schemes for all formulas are
consistent with $\EA+\neg\BS$. This gives a negative answer to
Question~6.9 of Belanger, Chong, Wang, Wong and Yang. The proof samples
a bounded Skolem hull and uses an unused coordinate to compare the
measures of two intervals.
\end{abstract}

\section{Results and conventions}

Write $[a]=\{x:x<a\}$ in a model of arithmetic. The numbers $a$ and
$b$ need not be standard. All definitions may use parameters. For a
class $\Gamma$ of formulas let $\mathrm{WPHP}(\Gamma)$ exclude
$\Gamma$-definable injections $[2b]\to[b]$ for every $b>0$. Let
$\mathrm{dWPHP}(\Gamma)$ exclude $\Gamma$-definable \emph{partial}
surjections $[b]\to[2b]$. Here we restrict the graph to the
indicated rectangle, require functionality there and require every
target to be hit. We impose no condition outside the rectangle.
Put
\[
  \both=\wall+\dual,
\]
where $\mathrm{FO}$ allows arbitrary first-order formulas. Reversing
the graph of an injection gives a partial surjection, so the second
scheme implies the first. The proof will never choose a preimage by
minimizing an unbounded formula inside a model.

We use the language $0,1,+,\cdot,\le$ and allow a countable expansion
by relation symbols. Bounded induction and all schemes refer to the
whole language. Write $M\cfb N$ for a bounded-elementary embedding
with cofinal image, identifying the source with its image.
We allow equality of the two models.

\begin{theorem}[Cofinal extension]\label{extension}
If $M$ is a countable model of $\ID+\wbd$, there is a countable
$N$ with $M\cfb N$ and $N\models\ID+\BS+\both$.
\end{theorem}

\begin{corollary}[Conservation]\label{conserve}
The theory $\ID+\BS+\both$ is conservative over $\ID+\wbd$ for
sentences of the form
\begin{equation}\label{strict}
                  \forall\bar u\,\exists\bar v\,\theta(\bar u,\bar v),
                  \qquad \theta\text{ bounded}.
\end{equation}
Both theories may include the same additional universal closures
of bounded formulas.
\end{corollary}
\begin{proof}
If the base theory fails to prove \eqref{strict}, take a countable countermodel $M$ with a
tuple $\bar u$ having no witness. In the extension of
Theorem~\ref{extension} a proposed witness tuple lies below some
$m\in M$. The bounded assertion that such a witness exists below $m$
reflects to $M$. The same argument reflects any violation of an
additional universal axiom. Apply first-order completeness.
\end{proof}

We use strict prenex $\Pi_2$ throughout. We make no claim for
arbitrary bounded quantifiers placed outside the displayed prefix.
For $\BS$ we use collection for a bounded matrix with a tuple of
existential witnesses. This gives collection for an existential block
followed by a bounded formula by collecting all the witnesses together.
An input box can likewise have any fixed finite dimension.

\sh{The base theory}
The only counting hypothesis in Theorem~\ref{extension} is bounded
doubling. Applying the free-relation doubling theorem
\cite[Theorem~1]{doubling} drops this hypothesis, giving conservation
over $\ID$. Indeed, substitute the defining bounded graph for the
free relation, keeping its parameters. Each induction instance remains
bounded. The proof below and the Lean verification of
Corollary~\ref{conserve} are independent of this external result.

\sh{A different choice of extension}
Let $\mathrm{exp}$ assert totality of $x\mapsto 2^x$.
For a proper cut $I$ in $M$ we say that $N$ leaves $I$ unfilled if
\begin{equation}\label{gap}
   \{z\in N:\exists a\in I\ (z\le a)\}
   =\{z\in N:\forall d\in M\setminus I\ (z<d)\}.
\end{equation}
A cut here is a nonempty initial segment closed under successor.

\begin{theorem}[Preserving cuts]\label{preserve}
Suppose $M$ is countable and $M\models\EA$. Given countably many
proper cuts of $M$, there is a countable $N$ with $M\cfb N$ and
$N\models\EA+\both$ leaving each of those cuts unfilled.
\end{theorem}

\begin{corollary}\label{separation}
There is a model of $\EA+\both+\neg\BS$. In particular, for every
$n\ge1$,
\[
  \EA+\mathrm{WPHP}(\Sigma_{n+1})\ \nvdash\ B\Sigma_n,
  \qquad
  \EA+\mathrm{WPHP}(\Sigma_{n+1})\ \nvdash\ I\Sigma_n .
\]
\end{corollary}

\subsection*{Relation to earlier work}

Paris \cite{Paris} proved $\Pi_2$ conservation of collection over
bounded induction. Belanger, Chong, Wang, Wong and Yang
\cite[Theorem~5.10]{BCWWY} proved that a countable model of
$I\Sigma_n+\mathrm{exp}$ has a cofinal $\Sigma_{n+1}$-elementary
extension satisfying $\mathrm{WPHP}(\Sigma_{n+1})$ and leaving a
prescribed countable family of cuts unfilled. They also discuss
weakening the counting hypothesis in Remark~5.11. Wang
\cite[Theorem~6.1]{Wang} combines such a construction with further
combinatorial principles at a fixed level.

Our Theorem~\ref{preserve} takes the base at $n=0$ and obtains the two
schemes at \emph{every} level in one model. For higher $n$ we do not
assert $\Sigma_{n+1}$-elementarity. This distinction matters for
\cite[Question~6.9]{BCWWY}, which asks whether
$\mathrm{WPHP}(\Sigma_{n+1})$ over $\EA$ yields induction or collection
one level lower. Corollary~\ref{separation} answers both questions
negatively. We follow the numbering in the authors' manuscript of
\cite{BCWWY}.

\sh{Idea of the proof}
A formula can change its truth value in a chain of bounded-elementary
extensions. We therefore evaluate it directly in the final model.
We sample this model using countably many coordinates, of which any
fixed tuple of parameters uses only finitely many. A change of an
unused coordinate with a boundedly definable inverse gives an
isomorphism of the sampled models fixing the parameters. This allows
even an unbounded graph to be compared at the two samples.

A preimage can depend on the sampled target, and we have no
bounded definition selecting one. We list the possible names of a
preimage and organize the targets for each name into ordered fibres.
Comparing consecutive members of a fibre lets us cancel a common
measure without traversing a nonstandard distance.

\section{An invariant probability}\label{probability}

Let $A$ be a countable model of $\ID$. Fix positive $c_i\in A$ for
$i\in\mathbb N$, chosen externally. Put
\[
                        X=\prod_{i\in\mathbb N}[c_i]^A.
\]
A bounded cylinder is the inverse image of a boundedly definable
subset of a finite coordinate box, with parameters in $A$. Such
cylinders form a countable Boolean algebra $\mathcal A$. A
\emph{name} is a function $t:X\to A$ depending on finitely many
coordinates with a boundedly definable graph on that box and a
uniform upper bound in $A$. This is equivalent to using a term
bound in the coordinates and parameters, since the box has fixed
bounds and all constants from $A$ are available.

A \emph{move} is a bijection $F:P\to Q$ between bounded cylinders
changing only one coordinate, say $i$. The new value of that
coordinate is a name, and the same is required of the inverse.
Use the identity off the indicated domain to obtain total maps when
taking preimages. Precomposition with a move preserves both bounded
cylinders and names. Indeed, the intermediate values can be quantified
within their old bounds.

\begin{lemma}\label{charge}
If $A\models\wbd$, there is a finitely additive probability $\mu$
on $\mathcal A$ with $\mu(P)=\mu(Q)$ for every move $F:P\to Q$.
\end{lemma}

\begin{proof}
Consider a finite list $F_j:P_j\to Q_j$ of desired equalities.
The vector
\[
        v(x)=\bigl(\ind_{P_j}(x)-\ind_{Q_j}(x)\bigr)_j
\]
takes only finitely many values. If their convex hull contains zero,
a probability on finitely many points of $X$ satisfies the list.
Otherwise the point of the convex hull closest to zero has
strictly positive inner product with every vector in the hull.
Approximating this point by a rational vector and clearing denominators
gives an integral linear combination of the coordinates positive everywhere. Reverse some moves and repeat
others according to these integer coefficients. The resulting list
of length $k\ge1$ has
\[
     d^+(x)\ge d^-(x)+1
\]
at every point, where $d^+$ and $d^-$ count the domains and ranges
containing it, with multiplicity.

Choose a finite box covering every coordinate used by the list,
including the changed coordinates. All these moves act on this box.
We can code the box by $[a]$ in $A$ for the product $a$ of its side
lengths. This uses a fixed number of multiplications and divisions
with remainder. These operations have bounded graphs and division
with remainder is available by bounded induction.

At every vertex give ourselves $k+1$ source slots and $k$ target
slots. Send the first $d^+(x)$ source slots along the outgoing edges
in list order. At their destinations place them in the first
$d^-$ target slots in incoming list order. Each move is a bijection
on its domain, so these assignments are injective. Send the remaining
slots at $x$ to unused slots at $x$ in order. There is room because
$k+1-d^+(x)\le k-d^-(x)$. All slot ranks are determined by a fixed
finite list of bounded tests. Thus this is a boundedly definable
injection
\[
                          [(k+1)a]\longrightarrow[ka].
\]
Taking its $k$-fold Cartesian power contradicts $\wbd$, since
$(k+1)^k\ge 2k^k$ and $ka>0$. These powers have standard exponents.

Each finite list is therefore feasible. In $[0,1]^{\mathcal A}$ the
conditions of finite additivity, normalization and invariance are
closed, so compactness gives $\mu$.
\end{proof}

The argument is local to boxes and only uses injections between
intervals. For a related connection between weak pigeonhole
principles and approximate Euler characteristics on all definable
sets, see Kraj\'i\v cek \cite[\S4]{Krajicek}.

\sh{When exponentiation is available}
If $A\models\EA$ we can use
\begin{equation}\label{uniform}
                     \mu(P)=\st\frac{|P_0|^A}{L}
\end{equation}
for a cylinder presented by $P_0$ in a box of internal size $L$.
Here standard part is taken by comparison with ordinary rationals.
Bounded comprehension, cardinalities and counting for coded sets
are available by \cite[I.1.36 and I.1.41]{HP}, as recalled in
\cite[\S2]{BCWWY}. In the relational case, a bounded predicate on a
box has a bit code by induction along the box, with the exponential
bound supplied as a parameter. Enlarging the box multiplies both
counts by the same factor. A move, on a box large enough for it and
its inverse, preserves the internal count. Thus \eqref{uniform} is
well defined and invariant.

\sh{Passing to countable unions}
Let $\Omega$ be the Stone space of ultrafilters on $\mathcal A$ and
write $\widehat P=\{u:P\in u\}$. The assignment
$\pp(\widehat P)=\mu(P)$ extends to a probability on the Borel sets
of $\Omega$. Indeed, these clopens form a basis, and any countable
disjoint union of clopens that is clopen reduces by compactness to a
finite union. We have a premeasure, and the basis is countable.

Each move induces a homeomorphism
$F_*:\widehat P\to\widehat Q$ by
\[
                   R\in F_*u\quad\Longleftrightarrow\quad
                   F^{-1}(R)\in u
                   \qquad(u\in\widehat P).
\]
Its inverse is induced by the inverse move. Restricting the move to
the preimage of any basic clopen in its range gives another move.
Consequently the homeomorphism preserves the measures on clopens,
and hence on all Borel subsets of its domain by uniqueness of the
extension.

\section{The sampled models}\label{sampled}

Fix $M\preccurlyeq_{\Delta_0} A$ with $M$ a model of $\ID$.
We use two choices for $A$ and the sizes $c_i$.
\begin{enumerate}
\item For Theorem~\ref{extension}, take a countable elementary
extension $A$ of $M$ with $c$ above every member of $M$, by
compactness and downward L\"owenheim--Skolem. Set $c_i=c$ for all $i$.
Use Lemma~\ref{charge} in $A$.
\item For Theorem~\ref{preserve}, take $A=M$ and a nondecreasing
cofinal sequence of positive sizes $c_i$ in $M$. Use
\eqref{uniform}.
\end{enumerate}

For $u\in\Omega$ identify two names $s,t$ if $\{x:s(x)=t(x)\}\in u$.
Let $H_u$ be the resulting structure, with pointwise arithmetic
and relations interpreted by membership in $u$. Write $t^u$ for
the class of a name $t$. All atomic tests on names are bounded
cylinders. Define
\[
           N_u=\{z\in H_u:\exists m\in M\ (z\le m)\},
\]
using constant names for elements of $A$.

\begin{lemma}\label{hull}
The structures $H_u$ and $N_u$ are countable models of $\ID$,
$A\preccurlyeq_{\Delta_0} H_u$ and $M\cfb N_u$.
In the first construction $N_u\models\BS$. In the second,
$H_u=N_u$ and $N_u\models\mathrm{exp}$.
\end{lemma}

\begin{proof}
There are countably many names. For each bounded formula $\delta$,
\begin{equation}\label{los}
 H_u\models\delta(\bar t^u)\quad\Longleftrightarrow\quad
 \{x:A\models\delta(\bar t(x))\}\in u.
\end{equation}
For the bounded existential step, take the least witness when
one exists and zero otherwise. The search bound, evaluated on names,
has an upper bound in $A$. Bounded induction gives the least witness
and its graph is bounded, so the resulting function is a name.
This proves \eqref{los} by induction on formulas. Applying it to
constants gives bounded elementarity. Induction up to any given
endpoint is a bounded test, hence $H_u\models\ID$.

The cut $N_u$ is closed under arithmetic because $M$ is. It inherits
bounded truth and bounded induction, giving $M\cfb N_u$. In the
second construction every name already has a bound in $M$, giving
$H_u=N_u$. For any $m\in M$ the assertion that every $x\le m$
has a power of two bounded by $2^m$ is a bounded assertion with old
parameters, using the bounded graph of exponentiation. Thus
exponentiation remains total.

In the first construction $c\in H_u$ lies above $N_u$. Suppose a
bounded formula $\delta(\bar x,\bar y)$, with parameters in $N_u$,
has witnesses throughout an input box $D$ of $N_u$. In $H_u$ let
\[
       P(d)\ \equiv\
       \forall\bar x\in D\ \exists\bar y\le d\
                           \delta(\bar x,\bar y).
\]
Here the box uses its original endpoints. We have $P(c)$ by
initiality and bounded absoluteness. Take the least $d\le c$ with
$P(d)$, using bounded induction in $H_u$. If $d$ were outside the
cut, its predecessor would still lie above the cut and would work
for the same reason. Hence $d\in N_u$, proving collection.
\end{proof}

\begin{lemma}\label{measurability}
Truth in $N_u$ of any fixed first-order formula on a tuple of names
belonging to $N_u$ is a Borel event. A move $F:P\to Q$ induces,
for each $u\in\widehat P$, an isomorphism
\begin{equation}\label{map}
      H_{F_*u}\longrightarrow H_u,\qquad
      t^{F_*u}\longmapsto (t\circ F)^u
\end{equation}
which restricts to an isomorphism $N_{F_*u}\to N_u$.
\end{lemma}
\begin{proof}
The event $t^u\in N_u$ is the countable union over $m\in M$ of
the clopens testing $t^u\le m$. We may read a name as zero outside
this event. Atomic truth is then Borel, and each existential
quantifier takes a countable union over the same list of names.
For \eqref{map}, the definition of $F_*u$ gives well-definedness
and preservation of atomic tests. The inverse move induces the
inverse map. Constants are fixed, so the cuts correspond.
\end{proof}

In particular the statement that a graph on fixed parameters and
an endpoint $b$ defines a partial surjection is invariant under
moves that change a coordinate unused by those names. The graph
may quantify over the entire cut.

\section{Transport along the fibres}\label{transport}

\begin{lemma}\label{null}
In each construction, almost surely $N_u\models\both$.
\end{lemma}

\begin{proof}
Fix a formula $G(x,y)$ with a tuple of parameter names, and a name
$b$ for the endpoint. Let $B$ be the event that the parameters
and $b$ belong to $N_u$, that $b>0$, and that $G$ restricted to
$[b]\times[2b]$ is functional and onto $[2b]$. We suppress the
superscript $u$ on values of names. The event $B$ is Borel by
Lemma~\ref{measurability}.

Choose a coordinate $i$ outside the finite supports of $b$ and
the parameters, with $3b\le c_i$ on $B$. In the first construction
every unused coordinate works, since $3b\in N_u$. In the second,
use a uniform bound in $M$ for the name $b$ and take $i$ late
enough. All moves below change only coordinate $i$, so they
preserve $B$ on their domains.

\sh{Blocks}
The following arithmetic takes place in $H_u$. The offsets need
not lie in $N_u$. Write $s$ for the value of coordinate $i$.
On $B$ divide its interval
into complete blocks of length $3b$ and a possible shorter last block.
For a complete block write $d$ for its left endpoint. Label its
positions by
\[
 \begin{array}{c@{\qquad}c@{\qquad}c}
   \text{side} & \text{position} & \text{label}\\[2pt]
   X_0 & d+x & x<b\\
   Y   & d+b+y & y<2b .
 \end{array}
\]
In this section $X_0,Y$ denote the corresponding events \emph{within}
$B$, across all complete blocks. Let $T$ be the remaining event
within $B$. These block tests apart from $B$ are bounded. To define
moves on the underlying cylinders always impose $b>0$, $3b\le c_i$
and the relevant block tests there, then restrict the resulting
maps of ultrafilters to $B$.

Translation sends the first side onto either half of the second.
Subtracting the offset of the incomplete block embeds it in the
first complete block, with bounded inverse on its image. Hence
\begin{equation}\label{balance}
    \pp(Y)=2\pp(X_0),\qquad \pp(T)\le\pp(X_0)+\pp(Y).
\end{equation}
We will prove $\pp(Y)\le\pp(X_0)$.

\sh{Selecting a name}
Enumerate the names as $t_0,t_1,\ldots$. At a point of $Y$ the
label $y$ belongs to the cut since it is less than $2b$. Select
the least \emph{standard index} $e$ for which $t_e<b$ and
$N_u\models G(t_e,y)$. Such an index exists by surjectivity.
The events $S_e$ of selecting $e$ are Borel and partition $Y$.
The values $t_e$ may depend on $s$.

\sh{A bounded predecessor map}
Fix $e$. Work first in $A$, holding the other coordinates fixed.
In a complete block make one ordered fibre for each $x<b$. Its
head is the position $d+x$. After it put, in increasing order,
all positions $d+b+y$ at which $t_e$ evaluates to $x$.
This evaluation uses the position being tested as coordinate $i$.
Every large-side position with $t_e<b$ therefore belongs to one
fibre. No assertion about $G$ is used in forming the fibres.

Every such position has an immediate predecessor, since its head
is an earlier candidate and bounded maximization is available.
The predecessor map is injective. Indeed, two positions with a common
predecessor would be in the same fibre, and the earlier would be a
better predecessor of the later one. Bounded search gives a bounded
inverse on the range. Thus this is a move. Denote the induced
partial successor on ultrafilters by $\sigma_e$, restricted to $B$.
It is measure preserving, and its range is exactly the part of
$Y$ with $t_e<b$.

\sh{Cancellation}
Let $R_e$ consist of the points of $Y$ that reach $S_e$ in a
standard finite number of $\sigma_e$ steps, including zero.
It is Borel. Write
\[
  M_e=Y\cap\sigma_e^{-1}(R_e),\qquad
  H_e=X_0\cap\sigma_e^{-1}(R_e).
\]
Since $R_e$ lies in the range of $\sigma_e$,
\begin{equation}\label{eqR}
   \pp(R_e)=\pp(M_e)+\pp(H_e).
\end{equation}
On the other hand $R_e=S_e\cup M_e$, and this union is disjoint.
Indeed, a point in the intersection would be selected and reach
another selected point by a positive finite path. Pull both graph
assertions back to the starting model by \eqref{map}. Each step
preserves the fibre label $x$, the offset and $b$, and strictly
increases the position. We would obtain $G(x,y)$ and $G(x,y')$
with $y<y'$, contrary to functionality. All the indicated labels
are in the cut. Cancelling $\pp(M_e)$ in \eqref{eqR} gives
\[
                              \pp(S_e)=\pp(H_e).
\]
This handles fibres of nonstandard length without assuming that
each selected position can reach its head in standard finite time.

\sh{Disjointness at a common head}
Suppose $u\in H_e\cap H_f$. From the same head there are finite
paths, one to a point of $S_e$ and one to a point of $S_f$.
Pull both claims back to $N_u$. Their arguments $x$ agree, being
the common head label. Functionality forces the two final $y$ labels
to agree in $N_u$.

It is important that the \emph{final ultrafilters} also agree.
Compose the underlying moves along each finite path. On a cylinder
in $u$ both compositions are defined, keep the same block and
leave every other coordinate unchanged. Their final positions are
$d+b+y$ in $H_u$, where the two pulled-back $y$ values agree.
Equality of the resulting coordinate names means pointwise equality
on a cylinder in $u$. The two compositions therefore have identical
pushforwards of $u$. The least selected index at that ultrafilter
is unique, giving $e=f$. This argument does not require the index
chosen by the enumeration to be preserved under an isomorphism.

Consequently
\[
   \pp(Y)=\sum_e\pp(S_e)=\sum_e\pp(H_e)\le\pp(X_0).
\]
Equation~\eqref{balance} now gives $\pp(B)=0$. There are only
countably many formulas, parameter names and endpoint names. Avoiding
all their exceptional events simultaneously proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{extension}]
In the first construction choose any $u$ in the measure-one event of
Lemma~\ref{null}. Lemma~\ref{hull} supplies collection, countability
and the required embedding.
\end{proof}

\sh{Other ratios}
In either construction, almost surely no first-order definable
partial function maps $[a]$ onto $[b]$ if $a>0$ and $b^k\ge2a^k$
for some positive standard $k$. Take its $k$-fold product, use
fixed-length radix coding and restrict the outputs to $[2a^k]$.
This covers every fixed positive fractional gap. The argument
gives no one-point pigeonhole principle at nonstandard $a$.

\section{Leaving cuts unfilled}\label{cuts}

\begin{proof}[Proof of Theorem~\ref{preserve}]
Use the second construction of Section~\ref{sampled}. Fix an old cut
$I$ and a name $t$ with old upper bound $a$. Present $t$ on a finite
box of internal size $L$. In $M$ put
\[
                C(z)=|\{v\text{ in the box}:t(v)\le z\}|^M.
\]
The graph of this count is bounded with suitable old bounds for
the codes. For example, code membership by $L$ bits and the running
counts by $L+1$ entries of width $L+1$ bits. Exponentiation supplies
the common bound, so comparisons with a prescribed rational fraction
of $L$ admit bounded least search.

We show that the two real numbers
\[
    \alpha=\sup_{z\in I}\st\frac{C(z)}{L},\qquad
    \beta=\inf_{z\in M\setminus I}\st\frac{C(z)}{L}
\]
coincide. Monotonicity gives $\alpha\le\beta$. If they differed,
choose an ordinary rational $r$ strictly between them. There is a
least $z\le a$ with $C(z)\ge rL$, since $C(a)=L$. This $z$ must
be outside $I$. Hence $z>0$ and $z-1$ is also outside $I$, giving
$\st(C(z-1)/L)\ge\beta>r$, a contradiction.

For every $h\in I$ and $d\notin I$ the event that $t^u$ fills the
gap in \eqref{gap} lies in $\{u:h<t^u\le d\}$. By \eqref{uniform}
this last event has probability
$\st(C(d)/L)-\st(C(h)/L)$. Its infimum over these pairs is zero.
The filling event is measurable by countability of $M$. Take the
union of these null events over all names and all specified cuts,
and also omit the null event of Lemma~\ref{null}. The remaining
samples work by Lemma~\ref{hull}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{separation}]
Start with a countable $M\models\EA+\neg\BS$ having a proper
$\Delta_1$-definable cut $I$. We recall the ingredients for this
standard choice. In a nonstandard model of PA take the hull of the
elements $\Sigma_1$-definable from a fixed nonstandard parameter.
It is countable, is $\Sigma_1$-elementary and fails $\BS$ by the
Paris--Kirby theorem, in the formulation of
\cite[Proposition~2.5(1) and Theorem~2.6]{Hull}. In particular it
satisfies $\EA$. The availability of $I$ follows from the proof of
Slaman's theorem \cite[Theorem~2.1]{Slaman}, as used in
\cite[\S5.2, proof of Theorem~5.10]{BCWWY}.

Apply Theorem~\ref{preserve} with this one cut. For clarity, we
give the preservation argument of Yokoyama
\cite[Lemma~5.8]{BCWWY} in the present case. Write $U,V$ for
$\Sigma_1$ definitions of $I$ and $M\setminus I$ respectively.
In $N$ use the two definitions
\[
           \exists y\ge x\ U(y),\qquad
           \exists z\le x\ V(z).
\]
They cover $N$ by \eqref{gap} and preservation of old witnesses.
They are disjoint, since $\exists z,y\,(z\le y\land V(z)\land U(y))$
would reflect to $M$ by cofinal bounded elementarity. Here one
brings the existential witnesses for $V$ and $U$ into the same
existential block. Thus the first formula defines precisely the
downward closure of $I$ in $N$, a proper successor-closed cut.

If $N\models\BS$, collect the witnesses for the disjunction of
these definitions on an interval $[0,d]$ with $d\in M\setminus I$.
The resulting common bound makes the first definition bounded on
that interval, contradicting bounded induction up to $d$. Hence
$N\not\models\BS$. Since $B\Sigma_n$ and $I\Sigma_n$ each imply
$\BS$ for $n\ge1$, this one model gives all the asserted
nonimplications.
\end{proof}

The two constructions have different purposes. A common upper bound
above the old model makes the cut proper and gives collection.
Cofinal old coordinate sizes keep the entire sampled hull in the
extension and allow a prescribed failure of collection to survive.
Both constructions use the same comparison of ordered fibres.

\section{Formal verification and scope}\label{lean}

The
\href{https://github.com/coharuhi/arithmetic/tree/ef784edd21c3c210cb9f150ff858977b150fd1b7/lean/FiniteBasis/Conservation}{Lean source at commit \texttt{ef784edd}}
uses Lean 4.36.0 and its standard library. The main declarations are
in \href{https://github.com/coharuhi/arithmetic/blob/ef784edd21c3c210cb9f150ff858977b150fd1b7/lean/FiniteBasis/Conservation/Statements.lean}{\texttt{Statements.lean}},
in namespace \texttt{FiniteBasis.Conservation}.

\sh{Checked statements}
\texttt{cofinalExtension} proves Theorem~\ref{extension} for the pure
arithmetic language. The arithmetic structures are discretely ordered
commutative semirings with least element zero and nonnegative
differences. The formal syntax has finite bounded blocks and single
unbounded existential quantifiers, with negation. Equality can be
expressed by two inequalities. Graph parameters range over arbitrary
finite tuples of the target model. The boundedness restriction on
formulas occurs in the source hypothesis $\wbd$ and in the matrix
of \eqref{strict}. Both target schemes range over the full syntax.

The declarations \texttt{conservation} and \texttt{conservationOver}
prove the semantic implication in Corollary~\ref{conserve}, including
the version with a common family of universal closures. The final
model quantifier has no countability restriction. In
\texttt{conservationFromDoubling} the implication from bounded
induction to bounded doubling appears as an explicit premise.

\sh{Implementation}
The development uses a bounded hull in an ultrapower to adjoin an
element above the starting model. It also constructs a countable
bounded-elementary submodel containing a given counterexample tuple.
The invariant probability is handled by integer approximations at
all precisions. An extension of a cone of integer-valued functions
replaces finite-dimensional separation. The formal construction
uses ultrafilters on the full power set with the $\sigma$-algebra
generated by the bounded cylinders. Only the restriction of each
ultrafilter to those cylinders enters the sampled arithmetic.
The proof of \texttt{Blocks.Request.null} implements the cancellation
in Section~\ref{transport}. The declaration
\texttt{Scene.simultaneous} removes the countable union of exceptional
events.

\sh{Outside Lean}
The passage from semantic consequence to derivability uses first-order
completeness. The expansion by arbitrary relation symbols, the
free-relation doubling result of \cite{doubling}, the observation
on other ratios and the varying-size construction in
Theorem~\ref{preserve} are outside this verification. In particular,
Corollary~\ref{separation} is a paper proof.

\sh{Reproduction}
Run \texttt{bash lean/verify.sh} at the repository root with the
pinned full Linux release. The
\href{https://github.com/coharuhi/arithmetic/actions/runs/53627887756}{verification run}
checks the statements, replays the modules and checks the exported
proofs with the Lean kernel and Nanoda. The audited theorems use only
\texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}.

\sh{Methodology}
The author chose the problem and directed the project. OpenAI
ChatGPT and Codex (GPT-6, including three parallel agents for the
Lean work) developed the mathematical arguments, searched the
literature, wrote the formal proofs and drafted the manuscript.
The formal statements and the arguments outside Lean merit
independent review.

\end{document}